\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Digit cancellation and a cubic supercongruence at base 24},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}

\newcommand{\proofto}[1]{\hfill\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}
\allowdisplaybreaks[1]
\newcommand{\vp}{v_p}
\newcommand{\ZZ}{\mathbb Z_p}
\newcommand{\coef}[1]{[T^{#1}]}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\title[Digit cancellation at base 24]{Digit cancellation and a cubic supercongruence at base 24}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'{c}}
\address{Independent researcher, Croatia}
\date{December 30, 2026}
\begin{document}
\begin{abstract}
We study the partial sums of the central trinomial factorial ratio $(3k)!/(k!)^3$ at $1/24$ for primes $p>3$ congruent to $2$ modulo $3$. We give a proof of the valuation bound and the even prime-power congruence in Zhi-Wei Sun's Conjecture~16(iii). At odd powers we obtain a companion congruence in terms of the first truncation. In particular the valuation at length $p^s$ is exactly the ceiling of $s/2$. We deform the sum by one parameter and prove a divisibility estimate for every coefficient. This estimate allows the two terminating evaluations of Wang and Sun to be used at arbitrary depth.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
For a nonnegative integer $k$ and a positive integer $M$ put
\[
 a_k=\binom{2k}{k}\binom{3k}{k}\frac{1}{24^k}
     =\frac{(3k)!}{(k!)^3\,24^k},
 \qquad A(M)=\sum_{k=0}^{M-1}a_k .
\]
Throughout, $p>3$ is prime, $p\equiv2\pmod3$, $\ZZ$ is the ring of $p$-adic integers and $\vp$ is the valuation normalized by $\vp(p)=1$, with $\vp(0)=+\infty$. All congruences are in $\ZZ$ unless otherwise indicated.

In Conjecture~16 of his 2019 collection, Zhi-Wei Sun~\cite{Sun} asks for evaluations of these sums at $M=p$, a related first moment, and estimates at longer truncations. Wang and Sun~\cite[Theorem~1.2 and Corollary~1.2, (1.15)]{WS} proved parts (i) and (ii). Their evaluation in the prime class considered here is
\begin{equation}\label{first}
 A(p)\equiv p\binom{2(p+1)/3}{(p+1)/3}^{-1}\pmod{p^2}.
\end{equation}
In particular $A(p)\equiv0\pmod p$. We use this cancellation at a single digit repeatedly.

\subsection*{Main results}
\begin{introtheorem}[Intervals of length a power of $p$]\label{A}
For all integers $s,h\ge0$,
\[
 \sum_{h p^s\le k<(h+1)p^s}a_k\in p^{\lceil s/2\rceil}\ZZ .
\]
In particular $\vp(A(M))\ge\lceil \vp(M)/2\rceil$ for every $M\ge1$.
\proofto{digits}
\end{introtheorem}

\begin{introtheorem}[Even and odd truncations]\label{B}
For every integer $r\ge0$,
\begin{align}
 A(p^{2r})&\equiv(-p)^r\pmod{p^{r+2}},\label{even}\\
 A(p^{2r+1})&\equiv(-p)^r A(p)\pmod{p^{r+2}}.\label{odd}
\end{align}
Consequently $\vp(A(p^s))=\lceil s/2\rceil$ for every integer $s\ge0$.
\proofto{finish}
\end{introtheorem}
The bound for $A(M)$ and \eqref{even} are precisely the two assertions of \cite[Conjecture~16(iii)]{Sun}, since $\lceil s/2\rceil=\lfloor(s+1)/2\rfloor$. The calculation at odd depth also explains why the single factor $p$ in \eqref{first} persists after normalization. For instance at $p=5$ the first three positive depths give $A(5)\equiv5\pmod{25}$, $A(25)\equiv-5\pmod{125}$ and $A(125)\equiv-25\pmod{125}$.

\section{Proof strategy and dependencies}
Wang and Sun~\cite[Lemma~3.1 and proof of Theorem~1.2]{WS} use two terminating identities and a linear interpolation at prime length. At length $p^s$ a denominator in the interpolation may contain $p^{s-1}$. A termwise second-order error can therefore have valuation only two, irrespective of $s$.

Our main step is to sum coefficients of the deformation before estimating them. A nonzero carry costs a power of $p$ and can affect two adjacent digits. A correction involving a longer string costs at least half its length. Every remaining free digit gives the cancellation in \eqref{first}. In the deformed sum we reserve the highest digit for the powers of the parameter. Finally we remove two levels at a time from the two factorial evaluations. At even depth their normalized first corrections are proportional to the interpolation nodes.

\begin{center}
\begin{tikzpicture}[font=\footnotesize,node distance=7mm and 6mm,
 b/.style={draw,rounded corners=2pt,align=center,text width=39mm,minimum height=11mm,inner sep=2pt},
 e/.style={-{Stealth[length=2mm]},semithick}]
\node[b,dashed,draw=citeblue] (c) {Prime cancellation\\ \eqref{first} from \cite{WS}};
\node[b,right=of c] (d) {Unit factorials\\and digit bounds, \S\ref{digits}};
\node[b,right=of d,thick,fill=black!7] (a) {Theorem~\ref{A}\\aligned intervals};
\node[b,below=of d] (f) {Coefficient estimate\\ \S\ref{inter}};
\node[b,below=of c,dashed,draw=citeblue] (w) {Two evaluations\\ \cite[Lemma~3.1]{WS}};
\node[b,below=of w] (g) {Paired levels\\ \S\ref{pair}};
\node[b,below=of f] (t) {Interpolation\\ \eqref{interp}};
\node[b,right=of t,thick,fill=black!7] (r) {Theorem~\ref{B}\\both parities, \S\ref{finish}};
\draw[e] (c)--(d); \draw[e] (d)--(a); \draw[e] (d)--(f);
\draw[e] (w)--(g); \draw[e] (f)--(t);
\draw[e] (t)--(r); \draw[e] (g.south)--++(0,-.38)-|(r.south);
\end{tikzpicture}
\end{center}
The arrows indicate how inputs are used. The shaded boxes give
the main results. The dashed boxes identify previously established
formulas whose proofs are included here in \S\ref{digits} and
\S\ref{pair}. The vanishing modulo $p$ is proved before the digit
argument, and its refinement modulo $p^2$ follows later.

\section{Terminating sums, carries and unit factorials}\label{digits}
\subsection*{Two finite identities with a common certificate}\label{cert}
We begin with the two terminating sums of Wang and Sun~\cite[Lemma~3.1]{WS}.
We give the telescoping step in detail, so that the identities and
the initial congruence \eqref{first} can be checked within this paper.
For a number or indeterminate $u$ set
$(u)_k=\prod_{i=0}^{k-1}(u+i)$, with $(u)_0=1$.
For $z=3m+b$ with $m\ge0$ and $b\in\{1,2\}$ put
\[
 t_{z,k}=\prod_{i=1}^k\frac{(z-3i+2)(z-3i+1)}{8i(i-z)}
 \quad(0\le k\le m),\qquad V_z=\sum_{k=0}^m t_{z,k}.
\]
The empty product is one, and the factors $i-z$ are nonzero since
$m<z$. We shall use
\begin{equation}\label{finite}
 V_z=2^{-m}\frac{(b/3+1/6)_m}{(b/3)_m}.
\end{equation}
For $m=0$ the formula reads $1=1$. For $m=1$ its two sides are
$1-6/24=3/4$ at $z=4$ and $1-12/32=5/8$ at $z=5$.
Take $m\ge2$ and write
\[
 L_k=(z-3k-1)(z-3k-2),\quad
 H_k=(z-k-1)(z-k-2)(z-k-3),\quad W_k=4k+3-2z .
\]
The smallest $z-k-3$ for $0\le k\le m$ is at least $2m-2>0$.
Extend $t_{z-3,m}$ and $t_{z,m+1}$ by zero, as their numerator
products acquire a zero at these indices. For $0\le k\le m$ one has
\[
 \frac{t_{z,k+1}}{t_{z,k}}=-\frac{L_k}{8(k+1)(z-k-1)},\qquad
 \frac{t_{z-3,k}}{t_{z,k}}=\frac{(z-3)L_k}{H_k}.
\]
For the second ratio, the numerator products telescope to
$L_k/((z-1)(z-2))$ and the remaining denominator factors give
$(z-1)(z-2)(z-3)/H_k$.
Set
\[
 g_k=\frac{8kW_k}{(z-k-1)(z-k-2)}\qquad(0\le k\le m+1).
\]
The identity
\begin{equation}\label{tel}
 g_{k+1}t_{z,k+1}-g_kt_{z,k}
   =4t_{z,k}-\frac{2z-5}{z-3}t_{z-3,k}
\end{equation}
follows on dividing by $t_{z,k}$ and multiplying by $H_k$.
Indeed, the required polynomial equality is
\[
 -L_kW_{k+1}-8k(z-k-3)W_k=4H_k-(2z-5)L_k.
\]
Here $2z-5-W_{k+1}=4(z-k-3)$. Cancelling $4(z-k-3)$
reduces the equality to
\[
 (z-3k-1)(z-3k-2)-2k(4k+3-2z)=(z-k-1)(z-k-2),
\]
whose two sides expand to $(z-k)^2-3(z-k)+2$.
The endpoint terms in the sum of \eqref{tel} vanish because
$g_0=0$ and $t_{z,m+1}=0$. Thus
\[
 V_z=\frac{2z-5}{4(z-3)}\,V_{z-3}
    =\frac{m-1+b/3+1/6}{2(m-1+b/3)}\,V_{z-3}.
\]
Induction gives \eqref{finite}. In particular the same expression
covers the two residue classes of $z$ without a computer algebra step.

\subsection*{Cancellation at one digit}
We first prove just the vanishing modulo $p$ needed for the digit
argument. Write $p=6h-1$ with $h\ge1$. Then $m=(p-2)/3=2h-1$.
The recurrence $a_k/a_{k-1}=(3k-2)(3k-1)/(8k^2)$ follows by
cancelling the factorials in the definition. For $1\le k\le m$
the corresponding factor of $t_{p,k}$ is congruent to this ratio
modulo $p$. Above $m$ and below $p$ we have $3k\ge p$, so
$p\mid (3k)!$ but $p\nmid k!$. It follows that
\[
 A(p)\equiv V_p=2^{1-2h}\frac{(5/6)_{2h-1}}{(2/3)_{2h-1}}\pmod p.
\]
In the numerator the index $h-1$ gives $5/6+h-1=p/6$.
The denominator factors are $(3i+2)/3$ with $3i+2\le6h-4<p$.
This proves $A(p)\equiv0\pmod p$. The precise first digit of
$A(p)/p$ will follow after interpolation.

\subsection*{Digits and carries}

Write $k=\sum_{i=0}^{L-1}d_i p^i$ with $0\le d_i<p$, allowing leading zeros. Set $n_i=\lfloor k/p^i\rfloor$ and
\[
 q_i=\lfloor3k/p^i\rfloor-3n_i \in\{0,1,2\},\qquad
 q_0=0,\qquad q_{i+1}=\left\lfloor\frac{3d_i+q_i}{p}\right\rfloor.
\]
The recursion follows by division by $p$ of $3n_i+q_i$. The terminal value $q_L$ may be nonzero. For $m\ge0$ put $U(m)=\prod_{1\le j\le m,\,p\nmid j}j$. Define
\[
 R_i(n)=\frac{U(3n+q_i)}{U(n)^3}\,24^{-p^i d_i}.
\]
During a digit summation the carries will be fixed. In $R_i(n)$ the variable $n$ is always congruent to $d_i$ modulo $p$, and $d_i$ denotes its least nonnegative residue. Thus truncating this argument to any positive number of digits leaves the factor $24^{-p^i d_i}$ unchanged.
\begin{lemma}\label{local}
We have
\begin{equation}\label{factor}
 a_k=q_L!\prod_{i=0}^{L-1}p^{q_{i+1}}R_i(n_i).
\end{equation}
For $1\le \ell\le L-i$ put $n_{i,\ell}=\sum_{j=0}^{\ell-1}p^j d_{i+j}$. Then
\begin{equation}\label{expand}
 R_i(n_i)=R_i(d_i)+
 \sum_{\ell=2}^{L-i}\big(R_i(n_{i,\ell})-R_i(n_{i,\ell-1})\big).
\end{equation}
Each difference at length $\ell$ is in $p^{\ell-1}\ZZ$.
\end{lemma}
\begin{proof}
Separate the $\lfloor m/p\rfloor$ multiples of $p$ in $m!$.
Removing one factor $p$ from each leaves the product
$\lfloor m/p\rfloor!$. Hence $m!=p^{\lfloor m/p\rfloor}\lfloor m/p\rfloor!\,U(m)$.
Since $n_i=pn_{i+1}+d_i$, we have
$\lfloor(3n_i+q_i)/p\rfloor=3n_{i+1}+q_{i+1}$. Division gives the exact step
\[
 \frac{(3n_i+q_i)!}{(n_i!)^3}
 =p^{q_{i+1}}\frac{U(3n_i+q_i)}{U(n_i)^3}
   \frac{(3n_{i+1}+q_{i+1})!}{(n_{i+1}!)^3}.
\]
The exponent is the difference $(3n_{i+1}+q_{i+1})-3n_{i+1}$. At $i=L$ the remaining ratio is $q_L!$. The digit factors of $24^{-k}$ give \eqref{factor}.

Equation~\eqref{expand} telescopes. For $e\ge1$, a product of the units in any interval of length $p^e$ is congruent to $-1$ modulo $p^e$. In fact inverse pairs cancel in the group of units, whose only elements of square one are $1$ and $-1$ since $p$ is odd. Thus replacing $n$ by $n+bp^e$, for $b\ge0$, multiplies the numerator of the unit ratio by $(-1)^{3b}$ modulo $p^e$ and its denominator by the same factor. Take $e=\ell-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
The case $s=0$ follows from integrality. Choose $L\ge s$ so that all indices in the interval are less than $p^L$. The digits at positions $i\ge s$ are fixed and those at $0\le i<s$ vary independently. Sum first over possible lists of carries $q_1,\dots,q_L$. For each fixed list, impose the constraints
\begin{equation}\label{range}
 p q_{i+1}\le3d_i+q_i<p(q_{i+1}+1).
\end{equation}
Each restricts just one digit. Every $k$ belongs to exactly one such list.

Distribute the products in \eqref{factor} using \eqref{expand}. For each resulting choice of factors, mark positions according to the following rules.
\begin{itemize}
\item If $q_{i+1}>0$, mark $i$ and $i+1$, omitting a position beyond $L-1$. The factor $p^{q_{i+1}}$ accounts for at least one power of $p$.
\item A selected difference of length $\ell\ge2$ marks $i,\ldots,i+\ell-1$. It accounts for at least $\ell-1$ powers of $p$.
\end{itemize}
The number of positions in their union is at most twice the sum of the indicated exponents, since $\ell\le2(\ell-1)$.

More explicitly, let $\ell_i=1$ denote a selected initial term
$R_i(d_i)$ and $\ell_i>1$ a difference of that length. For fixed
carries and choices the available exponent is at least
$E=\sum_i q_{i+1}+\sum_i(\ell_i-1)$. Every product admits this
common factor $p^E$, independently of the allowed digits. Overlaps
of marked intervals can only reduce their union, which therefore
has at most $2E$ elements.

If a variable position $i$ is unmarked, then $q_i=q_{i+1}=0$, and the only factor depending on $d_i$ is $R_i(d_i)$. The range in \eqref{range} becomes $0\le d_i\le\lfloor(p-1)/3\rfloor$. Hence
\begin{equation}\label{free}
 \sum_{d_i}R_i(d_i)\equiv
 \sum_{d=0}^{\lfloor(p-1)/3\rfloor} \frac{(3d)!}{(d!)^3\,24^d}
 \equiv A(p)\equiv0\pmod p .
\end{equation}
Indeed $24^{p^i}\equiv24\pmod p$ and the omitted $a_d$, $d<p$, contain $p$ in their numerators. For each fixed assignment of the marked digits, the sum over
the unmarked digits is a product of the sums in \eqref{free}
times a factor divisible by $p^E$. This factorization is legitimate
because the constraints in \eqref{range} are separate and the
dependence of every selected difference lies inside its marked
interval. These independent sums supply one further power per
unmarked variable position. If $m$ of the $s$ variable positions are marked, the total valuation is at least $\lceil m/2\rceil+s-m\ge\lceil s/2\rceil$. This holds for every choice of factors and every carry list. Finally write $M=u p^s$ with $s=\vp(M)$ and add the $u$ consecutive intervals.
\end{proof}

\subsection*{A variant with a weight}
We record a consequence for which the first digit need not cancel.
Call a function $P$ from the nonnegative integers into $\ZZ$ congruence preserving if
\[
 m\equiv n\pmod{p^e}\quad\Longrightarrow\quad
 P(m)\equiv P(n)\pmod{p^e}\qquad(e\ge1).
\]
This includes every polynomial with coefficients in $\ZZ$.
\begin{proposition}\label{weighted}
For every such $P$ and all $s,h\ge0$,
\[
 \sum_{hp^s\le k<(h+1)p^s}P(k)a_k\in p^{\lfloor s/2\rfloor}\ZZ .
\]
\end{proposition}
\begin{proof}
Take $s\ge1$, the remaining case following from integrality. With
$n_{0,\ell}$ as in Lemma~\ref{local}, write
\[
 P(k)=P(d_0)+
 \sum_{\ell=2}^L\big(P(n_{0,\ell})-P(n_{0,\ell-1})\big).
\]
Each difference is divisible by $p^{\ell-1}$ since the arguments have
the same first $\ell-1$ digits. Freeze $d_0$ and count only positions
$1,\ldots,s-1$ in the proof of Theorem~\ref{A}. If the first term
is chosen, it is constant during these summations. A chosen difference
of length $\ell$ additionally marks positions $1,\ldots,\ell-1$,
of which at most $\ell-1$ belong to the count. Its divisibility covers
all the new marks. Hence if $m$ of the counted positions are marked,
the valuation is at least
\[
 \lceil m/2\rceil+s-1-m\ge\lceil(s-1)/2\rceil=\lfloor s/2\rfloor.
\]
This bound survives the final sum over $d_0$. At $s=1$, $h=0$ and
$p=5$ the weight $P(k)=k$ gives $1/4$ modulo $5$, since the terms at
$k\ge2$ vanish. Thus the extra digit in the unweighted estimate at odd
depth cannot be required for all weights.
\end{proof}

\section{A coefficient estimate for the deformation}\label{inter}
Let $s\ge1$ and $Q=p^s$. Using the rising factorial defined in \S\ref{digits}, consider
\[
 F_s(T)=\sum_{k=0}^{Q-1}
 \frac{((1-QT)/3)_k\,((2-QT)/3)_k}{(1-QT)_k\,k!}
 \left(\frac98\right)^k .
\]
We write $\coef{j}$ for coefficient extraction in the expansion at zero. In particular $F_s(0)=A(Q)$. To see this and to keep track of denominators, multiply both
upper rising factorials out. Their product is
\[
 3^{-2k}\prod_{\substack{1\le j\le3k\\3\nmid j}}(j-QT).
\]
At $T=0$ the product without the power of three equals
$(3k)!/(3^k k!)$. The denominator is then $(k!)^2$, and
$3^{-3k}(9/8)^k=24^{-k}$. After dividing the summand by this
constant value, reinsert all multiples of three in the numerator
and cancel them in the denominator. Thus the $k$th summand is
\begin{equation}\label{def}
 a_k\frac{\prod_{j=1}^{3k}(1-QT/j)}
 {\prod_{j=1}^k(1-QT/(3j))(1-QT/j)}.
\end{equation}
Because $j<Q$ in the denominator, each inverse factor is a power series converging at every $T\in\ZZ$. In the numerator $3k<3Q<pQ$, so its coefficients are integral.

\begin{proposition}\label{coefficient}
For all integers $j\ge0$,
\[
 \coef{j} F_s(T)\in p^{j+\lfloor s/2\rfloor}\ZZ .
\]
\end{proposition}
\begin{proof}
Set $L=s$ in \eqref{factor}. For $0\le i<s$ let
\[
 D_i(T)=
 \frac{\prod_{1\le u\le 3n_i+q_i,\,p\nmid u}(1-p^{s-i}T/u)}
 {\prod_{1\le u\le n_i,\,p\nmid u}
 (1-p^{s-i}T/(3u))(1-p^{s-i}T/u)}.
\]
Sorting the factors of \eqref{def} by the exact power of $p$ dividing their indices gives
\begin{equation}\label{sorted}
 q_s!\prod_{u=1}^{q_s}(1-T/u)
 \prod_{i=0}^{s-1} p^{q_{i+1}}R_i(n_i)D_i(T).
\end{equation}
The first product accounts for $j=Q,2Q$ when present in the original numerator. Since $q_s\le2$, its degree $b$ terms have $0\le b\le q_s$ and are integral. Each $D_i$ has constant term one and
\[
 \coef{b_i}D_i(T)\in p^{(s-i)b_i}\ZZ\qquad (b_i\ge1),
\]
by expansion in the variable $p^{s-i}T$. With the carries fixed, this coefficient depends only on digits $i,\ldots,s-1$.

Choose terms with $b+\sum_i b_i=j$. Reserve $b$ powers from $p^{q_s}$ and $b_i$ powers from each selected coefficient of $D_i$. These supply $p^j$. We need $\lfloor s/2\rfloor$ additional powers. Count positions $0,\ldots,s-2$ only, an empty set for $s=1$.
\begin{itemize}
\item Mark as in the proof of Theorem~\ref{A} for the differences in \eqref{expand} and the carries $q_1,\ldots,q_{s-1}$. The terminal carry $q_s$ restricts only the highest digit, which is outside the count.
\item If $b_i>0$, mark the positions from $i$ to $s-2$. There are $s-i-1$ of these, and $(s-i-1)b_i$ powers of $p$ remain after the reservation.
\end{itemize}
To make the count explicit, choose initial terms or differences of lengths $\ell_i$ in \eqref{expand}. After removing $p^j$ the remaining guaranteed exponent is
\[
 E'=(q_s-b)+\sum_{i=0}^{s-2}q_{i+1}
     +\sum_{i=0}^{s-1}(\ell_i-1)
     +\sum_{i=0}^{s-1}(s-i-1)b_i .
\]
Here $q_s-b\ge0$. The number of marked positions among $0,\ldots,s-2$ is at most $2E'$, even if several of the marked strings overlap.
Fix the highest digit and all marked digits before summing over the remaining positions. The highest digit satisfies \eqref{range} independently since its entering and leaving carries are fixed. An unmarked position again gives exactly the independent sum \eqref{free}, as no selected positive-degree coefficient involves it. The same count as before gives at least $\lceil(s-1)/2\rceil=\lfloor s/2\rfloor$ additional powers, proving the claim.
\end{proof}

Write $E_s(a)=F_s(a)$ for $a=1,2$. The constant and linear terms cancel in $F_s(0)-2F_s(1)+F_s(2)$. Indeed, writing $f_j=\coef{j}F_s(T)$, one obtains
\[
 F_s(0)-2F_s(1)+F_s(2)=\sum_{j\ge2}(2^j-2)f_j.
\]
Every term has valuation at least $j+\lfloor s/2\rfloor$
and these lower bounds tend to infinity. Since the indicated
ideal is closed in $\ZZ$, we conclude
\begin{equation}\label{interp}
 A(p^s)\equiv 2E_s(1)-E_s(2)\pmod{p^{\lfloor s/2\rfloor+2}} .
\end{equation}

\section{Two levels of the terminating evaluations}\label{pair}
For $a\in\{1,2\}$ let $b\in\{1,2\}$ satisfy $b\equiv aQ\pmod3$. Define
\[
 m=(aQ-b)/3,\qquad \beta=b/3,\qquad \alpha=\beta+1/6.
\]
The parameter $b$ depends on $s$ and $a$ and is unchanged when $s$ decreases by two. We set $E_0(a)=1$. For $s\ge1$ one numerator parameter at $T=a$ is $-m$, where $0\le m<Q$. The denominator parameter $1-aQ$ gives no zero up to $k=Q-1$. At $T=a$ the ratio of successive summands, from $k-1$ to $k$, is
\[
 \frac{(3k-2-aQ)(3k-1-aQ)}{8k(k-aQ)}.
\]
Thus the sum up to $m$ equals $V_{aQ}$ and the remaining terms vanish.
By \eqref{finite}, which proves the identities in \cite[Lemma~3.1, (3.1)--(3.2)]{WS},
\begin{equation}\label{eval}
 E_s(a)=2^{-m}\frac{(\alpha)_m}{(\beta)_m}.
\end{equation}
Indeed the upper parameters and the lower parameter are $(-m,1/3-m;-3m)$ for $b=1$ and $(-m,-1/3-m;-3m-1)$ for $b=2$. The corresponding ratios are $(1/2)_m/(1/3)_m$ and $(5/6)_m/(2/3)_m$. Formula~\eqref{eval} holds also at $s=0$ by the empty product convention.

\subsection*{The normalized evaluations at prime length}
We now complete a direct verification of Wang and Sun's
\eqref{first}. Again let $p=6h-1$. For the two nodes at $s=1$,
\[
 E_1(1)=2^{1-2h}\frac{(5/6)_{2h-1}}{(2/3)_{2h-1}},\qquad
 E_1(2)=2^{1-4h}\frac{(1/2)_{4h-1}}{(1/3)_{4h-1}}.
\]
Write $A_*=(h-1)!$, $B_*=(2h-1)!$, $D_*=(3h-1)!$ and
$J_*=(4h-1)!$. All four are units. In the first numerator
there is exactly one factor $p/6$, at index $h-1$ starting from
zero. In the second numerator there is exactly one factor $p/2$,
at index $3h-1$. In each case all remaining factors reduce to the
differences of their indices from the exceptional index, since the
length is less than $p$. Their respective products modulo $p$ are
$(-1)^{h-1}A_*^2$ and $(-1)^{3h-1}D_*A_*$.
For the denominators use
$2/3\equiv4h$ and $1/3\equiv2h\pmod p$.
Both products end at $6h-2=p-1$. Pairing inverse residues gives
$(p-1)!\equiv-1\pmod p$, so the denominator products reduce to
$-1/J_*$ and $-1/B_*$, respectively. Therefore
\begin{align}
 E_1(1)/p&\equiv (-1)^h 2^{1-2h}A_*^2 J_*/6\pmod p,\label{node1}\\
 E_1(2)/p&\equiv (-1)^{3h}2^{-4h}D_* A_* B_*\pmod p.\label{node2}
\end{align}
To simplify these values split the factorial $J_*$ into even and odd
factors. The even ones multiply to $2^{2h-1}B_*$. For the odd ones
use $2i-1\equiv-2(3h-i)\pmod p$ for $1\le i\le2h$.
This gives
\[
 J_*\equiv 2^{4h-1}B_*D_*/A_*\pmod p .
\]
The two halves of $(p-1)!$ have respective products $D_*$
and $(-1)^{3h-1}D_*$ modulo $p$. Hence $D_*^2\equiv(-1)^h$.
Insert $A_*\equiv2^{4h-1}B_*D_*/J_*$ into \eqref{node1}.
Using $2^{6h-2}=2^{p-1}\equiv1\pmod p$ we find
\[
 E_1(1)/p\equiv\frac{2^{6h-1}B_*^2}{6J_*}
            \equiv\frac{B_*^2}{3J_*}\pmod p.
\]
The quotient of \eqref{node2} by \eqref{node1} is
$3\cdot2^{-2h}D_*B_*/(A_*J_*)\equiv3\cdot2^{1-6h}\equiv3/2$.
Now $C_*=\binom{4h}{2h}=J_*/(hB_*^2)$ and $6h\equiv1\pmod p$.
We conclude
\[
 C_* E_1(1)/p\equiv2,\qquad C_* E_1(2)/p\equiv3\pmod p .
\]
Equation~\eqref{interp} at $s=1$ gives $C_*A(p)/p\equiv2\cdot2-3=1$
modulo $p$. Since $4h=2(p+1)/3$, this is \eqref{first}.
The derivation of \eqref{interp} used only the earlier vanishing
modulo $p$, so the precision obtained here involves no circular step.

\subsection*{Unit products modulo the square of the prime}
For $x\in\ZZ$ let $G(x)$ denote the residue modulo $p^2$ of $(-1)^N U(N-1)$, choosing any positive integer $N\equiv x\pmod{p^2}$. The definition is independent of $N$, by the interval product used in Lemma~\ref{local} and the oddness of $p^2$. In particular $G(0)=1$ and
\begin{equation}\label{shift}
 \frac{G(x+1)}{G(x)}=
 \begin{cases}-x& p\nmid x,\\ -1&p\mid x.\end{cases}
\end{equation}
All equalities involving $G$ are in $\Z/p^2\Z$.
Let $r(x)$ be the representative of $x\bmod p$ in $\{1,\ldots,p\}$. Then
\begin{equation}\label{reflection}
 G(x)G(1-x)=(-1)^{r(x)}.
\end{equation}
At $x=0$ this follows from $G(1)=-1$. By \eqref{shift} the product changes sign at a step from $x$ to $x+1$ exactly when $p\nmid x$. The right side changes sign at the same steps, proving \eqref{reflection} on all residues.

For each $x\in\ZZ$ there is $c_x\in\Z/p\Z$ such that
\begin{equation}\label{linear}
 G(x+pt)/G(x)=1+pt c_x\qquad(t\in\ZZ).
\end{equation}
In fact $G(x+p)/G(x)$ is $-1$ times the product of $x+j$ for $0\le j<p$ with $p\nmid x+j$. This is $1$ modulo $p$. Replacing $x$ by $x+p$ multiplies the product by
$1+p\sum_{p\nmid x+j}(x+j)^{-1}=1$ modulo $p^2$, since the inverses run over all nonzero residues modulo $p$. Iterating and using the residue of $t$ modulo $p$ proves \eqref{linear}.

\subsection*{Stripping the multiples of the prime}
For $u\in\{\alpha,\beta,1-\alpha,1-\beta\}$ let $u'=(u+j_0)/p$ where $0\le j_0<p$ is the unique integer with $p\mid u+j_0$ in $\ZZ$. As $p\equiv-1\pmod6$ and $0<u<1$, we have $u'=1-u$ by taking $j_0=p-(p+1)u$. For $N\ge0$ the factors of $(u)_N$ divisible by $p$ have indices $j_0,j_0+p,\dots$ below $N$. Equivalently their indices are $j_0+ip$ for integers $0\le i<(N-j_0)/p$. Since $0\le j_0<p$, this upper limit is greater than $-1$, so its ceiling counts the indices even for $N=0$. Each corresponding factor is $p(u'+i)$. Using $j_0=pu'-u$, their number and product are
\begin{equation}\label{count}
 h=\ceil{\frac{u+N}{p}-u'},\qquad p^h(u')_h.
\end{equation}
The remaining factors have product $(-1)^NG(u+N)/G(u)$ modulo $p^2$ by \eqref{shift}.

\begin{lemma}\label{two}
For $s\ge2$ the quotient $E_s(a)/(-p E_{s-2}(a))$ is a unit. For $s\ge3$ it is $1$ modulo $p^2$. At $s=2$ it is $1+apC$ modulo $p^2$ for a constant $C$ independent of $a$.
\end{lemma}
\begin{proof}
Put $R=Q/p$, $S=Q/p^2$, $\beta'=1-\beta$, $\alpha'=1-\alpha$, and
\[
 m'=aR/3-\beta',\qquad m''=aS/3-\beta.
\]
Both are nonnegative integers by the consecutive residues of $aQ,aR,aS$ modulo three. The endpoints in the first application of \eqref{count} are $\alpha+m=1/6+aQ/3$ and $\beta+m=aQ/3$. Since $\alpha'=\beta'-1/6$, the counts are
\[
 \ceil{m'+1/6+1/(6p)}=m'+1,\qquad \ceil{m'}=m'.
\]
Thus one power of $p$ remains in the ratio. The new products are $(\alpha')_{m'+1}$ and $(\beta')_{m'}$. Their endpoints are $5/6+aR/3$ and $aR/3$. The counts at the next step are
\[
 \ceil{m''+(5/p-1)/6}=m'',\qquad \ceil{m''}=m'',
\]
including $p=5$. The products left after these two steps form exactly $(\alpha)_{m''}/(\beta)_{m''}$, so the cancellation with \eqref{eval} at $s-2$ is exact. The signs from the unit factors are $+1$ and $-1$ at the two steps, by the respective length differences $0$ and $1$. We obtain the unit congruence
\begin{align}
 \frac{E_s(a)}{-p E_{s-2}(a)}
 &\equiv 2^{m''-m}
 \frac{G(1/6+aQ/3)G(5/6+aR/3)}
 {G(aQ/3)G(aR/3)}
 \frac{G(\beta)G(1-\beta)}
 {G(\alpha)G(1-\alpha)}
 \pmod{p^2}.\label{ratio}
\end{align}
The constant product, obtained by dropping the shifts $aQ/3,aR/3$ from the $G$ factors, is one. To see this, write $p=6v+5$. The representatives for $1/6,1/2,1/3$ are respectively $v+1,3v+3,4v+4$. In \eqref{reflection}, the first two give the same sign and the third gives $+1$. Also $G(0)=1$, $\beta\in\{1/3,2/3\}$ and $\alpha\in\{1/2,5/6\}$.

Now $m''-m=-a S(p^2-1)/3$ and $2^{-(p^2-1)/3}\equiv1\pmod p$ since $3\mid p+1$. For $s\ge3$ the power of two is therefore one modulo $p^2$ and both shifts vanish modulo $p^2$. For $s=2$ only $aR/3=ap/3$ can affect the unit products. By \eqref{linear} their combined correction is $1+ap(c_{5/6}-c_0)/3$. Writing $2^{-(p^2-1)/3}\equiv1+pd\pmod{p^2}$, the correction from the power of two is $1+apd$. This gives $C=d+(c_{5/6}-c_0)/3$, independent of $a$.
\end{proof}

\section{The two prime-power congruences}\label{finish}
\begin{proof}[Proof of Theorem~\ref{B}]
For $r=0$ both congruences are identities. Let $r\ge1$. For $\epsilon\in\{0,1\}$ the exact product identity
\[
 E_{2r+\epsilon}(a)=(-p)^r E_\epsilon(a)
 \prod_{i=1}^r\frac{E_{2i+\epsilon}(a)}
 {-p E_{2i-2+\epsilon}(a)}
\]
follows by cancellation of the intermediate nonzero evaluations in \eqref{eval}. The factors in the product are units by Lemma~\ref{two}. At even depth only the factor with $i=1$ can differ from $1$ modulo $p^2$, and $E_0(a)=1$. Thus
\[
 E_{2r}(a)\equiv(-p)^r(1+apC)\pmod{p^{r+2}} .
\]
In \eqref{interp} the linear term disappears because $2(1+pC)-(1+2pC)=1$. This proves \eqref{even}. At odd depth all paired steps start at $s\ge3$, so
\[
 E_{2r+1}(a)\equiv(-p)^r E_1(a)\pmod{p^{r+2}},
\]
where $E_1(a)\in\ZZ$ by \eqref{def}. Apply \eqref{interp} at $s=2r+1$ and then at $s=1$ to obtain \eqref{odd}. The binomial coefficient in \eqref{first} is a unit since $2(p+1)/3<p$. Therefore $\vp(A(p))=1$. The leading terms in \eqref{even} and \eqref{odd} have respective valuations $r$ and $r+1$, strictly below their error exponents.
\end{proof}

\section{Worked example at the smallest prime}
Let $p=5$ and $s=2$. For example $k=24$ has $d_0=d_1=4$ and
$q_1=\lfloor12/5\rfloor=2$, $q_2=\lfloor14/5\rfloor=2$.
Formula~\eqref{factor} has terminal factor $2!$ and valuation
$2+2=4$. The same value follows from
$\lfloor72/5\rfloor+\lfloor72/25\rfloor-3\lfloor24/5\rfloor=4$.
For a free digit the range is $0,1$ and the sum in \eqref{free}
is $1+6/24=5/4$ modulo $5$. In the deformation the two nodes
have $m=8$ and $m=16$. In the first case $\beta=1/3$ and
$m'=1$, $m''=0$. In the second $\beta=2/3$ and $m'=3$, $m''=0$.
The second numerator count in both cases is
$\lceil(5/5-1)/6\rceil=0$. Hence no extra multiple of $5$
survives the second stripping. The interpolation error lies in
$5^3\ZZ$, and the linear corrections cancel to give $A(25)\equiv-5$
modulo $125$.

\section{Code and reproducibility}
The public computational supplement is archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25798198}{doi:10.5281/zenodo.25798198} \cite{repro}. The scripts and recorded outputs for this article are in \path{I_Base24/}. The finite computations are supplementary and do not certify the general proofs.

Running \texttt{python3 verify.py} with assertions enabled under Python 3.8 or later requires only the standard library. The script updates the valuation and unit of each term separately using
\[
 \frac{a_k}{a_{k-1}}=\frac{(3k-2)(3k-1)}{8k^2}\qquad(k\ge1).
\]
It tests the $23$ admissible primes below $200$ through depth two. The maximal depths for $p=5,11,17,23,29,41$ are extended to $8,5,4,4,3,3$, respectively. This gives $61$ positive depths and $136\,359$ complete intervals of positive depth inside the tested ranges. For $(p,s)=(5,1),(5,2),(5,3),(5,4),(11,2),(17,2)$ it also computes the coefficients through degree five by rational arithmetic and checks the two terminating values separately. These checks are independent of the digit expansion. A separate CUDA kernel in \path{gpu/residues.cu} checks $27$ cases at depth two and $5$ at depth four by the factorial ratio. The GPU and host checksums agree. The auxiliary script
\texttt{expanded.py} checks the certificate \eqref{tel} at each
applicable summation index and \eqref{finite} at all $667$ positive
integers $z\le1000$ prime to three. It also checks both normalized
prime evaluations for the $48$ admissible primes below $500$. The script \texttt{weights.py} checks Proposition~\ref{weighted} directly for three weights, including a function defined by digits. No finite verification is needed in the proofs.

\section*{Provenance statement}
OpenAI's ChatGPT and Codex assisted substantially with mathematical exploration, development of arguments, literature search, drafting and computational checks. This manuscript combines human-written and AI-generated text. Some parts have been checked and understood by the authors. Independent human review of the complete proof and formal verification remain pending.


\begin{thebibliography}{9}
\bibitem{Sun} Z.-W. Sun, \emph{Open conjectures on congruences}, Nanjing Univ. J. Math. Biquarterly \textbf{36} (2019), no.~1, 1--99. \href{https://doi.org/10.3969/j.issn.0469-5097.2019.01.01}{doi:10.3969/j.issn.0469-5097.2019.01.01}.
\bibitem{WS} C. Wang and Z.-W. Sun, \emph{Proof of some conjectural hypergeometric supercongruences via curious identities}, J. Math. Anal. Appl. \textbf{505} (2022), no.~1, 125575. \href{https://doi.org/10.1016/j.jmaa.2021.125575}{doi:10.1016/j.jmaa.2021.125575}. \href{https://arxiv.org/abs/2006.02918v3}{arXiv:2006.02918v3}.
\bibitem{repro} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c,  \emph{Reproducibility materials for seven papers on binomial periods and supercongruences}, Zenodo (2026), \href{https://doi.org/10.5281/zenodo.25798198}{doi:10.5281/zenodo.25798198}.
\end{thebibliography}
\end{document}